\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,fancyhdr}
\usepackage[hidelinks,pdfauthor={Sultan Zhanakhmetov},pdftitle={An Arithmetic Criterion for Non-Holonomicity and Its Application to Continued Fractions for Euler's Constant}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K}
\newcommand{\B}{B^*}

\newcommand{\lc}{\operatorname{lc}}
\newcommand{\dd}{\,\mathrm d}

\title{\vspace{-14mm}\Large\bfseries An Arithmetic Criterion for Non-Holonomicity\\[3pt]
and Its Application to Continued Fractions\\[3pt] for Euler's Constant}
\author{Sultan Zhanakhmetov}
\date{\small December 25, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that the partial numerators $\lambda_n$ in a Stieltjes continued fraction for Euler's constant, and the positive factors $q_n$ defined by $\lambda_n=q_nq_{n+1}$ and $q_1=1/6$, satisfy no nontrivial linear recurrence with polynomial coefficients. The result holds separately on each parity class. A congruence along indices $m(p-1)/r+j$ forces a P-recursive sequence to satisfy a constant-coefficient recurrence. For the half-period $(p-1)/2$, the Chebotarev density theorem restricts its characteristic roots to rational squares. A comparison of Christoffel functions then rules out this possibility for $q_n$. For $\lambda_n$ a quadratic growth estimate suffices without Chebotarev. We establish the required congruences by a block decomposition of Hankel matrices of divided Bernoulli polynomials. For every rational parameter and every positive even step, we also exclude algebraic multiplicative differences of any fixed order on every arithmetic progression.
\end{abstract}



\section{Introduction and main results}

The expansion studied here is
\begin{equation}\label{gamma}
 \gamma=\frac12+
 \cfrac{1/12}{1+\cfrac{\lambda_1}{1+\cfrac{\lambda_2}{1+\cfrac{\lambda_3}{1+\ddots}}}}.
\end{equation}
The identity at a single argument does not specify the coefficients uniquely. We fix them by a moment problem. Our Bernoulli convention is
\[
 \frac{t e^{at}}{e^t-1}=\sum_{k\ge0}B_k(a)\frac{t^k}{k!},
 \qquad B_k=B_k(0),\qquad B_1=-\tfrac12.
\]
Write
\begin{equation}\label{pos}
 \mu_k=(-1)^k\frac{B_{2k+2}}{2k+2},\qquad
 A_n=\det(\mu_{i+j})_{i,j<n},\qquad
 \B_n=\det(\mu_{i+j+1})_{i,j<n}.
\end{equation}
All matrix indices start at zero. Empty determinants are one. The notation $\B_n$ distinguishes a determinant from a Bernoulli number. Set
\begin{equation}\label{q}
 u_n=q_{2n+1}=\frac{2A_{n+1}A_n}{(\B_n)^2},\qquad
 v_n=q_{2n+2}=\frac{\B_{n+1}\B_n}{2A_{n+1}^2},
 \qquad \lambda_j=q_jq_{j+1}\quad(j\ge1).
\end{equation}
For example,
\[
\begin{array}{c|rrrr}
 j&1&2&3&4\\ \hline
 q_j&1/6&3/5&79/126&7230/6241\\
 \lambda_j&1/10&79/210&1205/1659&262445/209429
\end{array}
\]
We prove positivity and convergence of \eqref{gamma} in Section~\ref{sec:measure}.

A sequence is \emph{P-recursive} (holonomic) if
\begin{equation}\label{prec}
 \sum_{i=0}^s P_i(n)x_{n+i}=0
 \quad\text{for all sufficiently large integers }n,
 \qquad P_i\in\C[T],
\end{equation}
with at least one $P_i$ nonzero. If constant coefficients suffice, we call it \emph{C-recursive}. Changing finitely many entries does not affect either property.

\begin{thm}\label{main}
Neither $(q_j)_{j\ge1}$ nor $(\lambda_j)_{j\ge1}$ is P-recursive. Each of the four sequences $q_{2n+1},q_{2n+2},\lambda_{2n+1},\lambda_{2n+2}$ is itself non-P-recursive. Their ordinary generating series, and those of the two full sequences, are not D-finite.
\end{thm}

The distinction between the two sequences matters. Non-holonomicity need not persist under multiplication. For instance, the product of a nonzero sequence and its reciprocal is constant. We treat the partial numerators directly.

\subsection{Relation to earlier continued fractions}

Lu \cite{Lu,Lu2} developed continued-fraction corrections for harmonic approximations to $\gamma$. The finite list in Xu and You \cite{XY} includes $a_{2j}=q_j$ and $a_{2j+1}=-q_j$ for $1\le j\le6$. In the $r=2$ expansion recorded in \cite[Eq.~(1.7)]{Pak}, the external sign gives $b_1=-1/12$ and the displayed $b_2,b_3,b_4$ agree with $\lambda_1,\lambda_2,\lambda_3$. See also \cite{Sin}. These comparisons concern published initial values. Our definitions in \eqref{q} apply at every order.

Cao \cite{Cao} considered a different continued-fraction normalization. Jiu and Yin \cite[Section~3.3]{JY} related it to the J-fraction of the signed moments $B_{k+1}/(k+1)$. Their Propositions 15 and 16 establish nonvanishing of two determinant sequences. In Section~\ref{sec:signed} we give the exact conversion in their monic polynomial convention, including the signs and the exceptional zeroth moment. In particular the coefficient multiplying the preceding polynomial in that convention is $q_n^2$, whereas the numerators in \eqref{gamma} are $q_nq_{n+1}$.

Product evaluations for numerous related Hankel determinants appear in Dilcher and Jiu \cite{DJ,DJ2}. The denominator in a divided Bernoulli number changes the arithmetic of the determinant. We use that denominator to produce a Hilbert matrix in characteristic $p$. The resulting obstruction concerns fixed-order recurrences and specified multiplicative formulas. It does not decide the irrationality of $\gamma$.

\subsection{A family of divided Bernoulli moments}

Fix an even integer $r\ge2$ and $a\in\Q$. For $e=0,1$ put
\begin{equation}\label{family}
 b_k=\frac{B_{r(k+1)}(a)}{r(k+1)},\qquad
 D_e(n)=\det(b_{i+j+e})_{i,j<n},\qquad
 h_{e,n}=\frac{D_e(n+1)}{D_e(n)}.
\end{equation}
We suppress $r,a$ in this notation. If $r=2,a=0$, then $D_0(n)=A_n$ and $D_1(n)=(-1)^n\B_n$ by factoring signs from rows and columns.

For an eventually nonzero sequence $Y$, write $\delta Y(n)=Y(n+1)/Y(n)$ and $\delta^0Y=Y$. We call $Y$ \emph{algebraic over $\C(n)$} if some $0\ne P\in\C[T,X]$ satisfies $P(n,Y(n))=0$ for all sufficiently large $n$. This definition allows different roots at different indices.

\begin{thm}\label{general}
All the determinants in \eqref{family} are nonzero. For $L\ge1$, $b\ge0$ integers let $Y(n)=D_e(Ln+b)$.
\begin{enumerate}
\item No $\delta^kY$ is algebraic over $\C(n)$ for any fixed $k\ge0$.
\item The sequences $\delta Y$ and $\delta^kY$ for $k\ge3$ are not P-recursive.
\item For $r=2,a=0$ the same non-P-recursiveness holds for $k=2$.
\end{enumerate}
\end{thm}
We do not infer the second-order assertion for general $r,a$ from the dyadic estimates. The negative valuation argument used for higher orders has a different sign pattern at order two.

\section{Congruences and linear recurrences}\label{sec:criterion}

For a prime $p$ we normalize $v_p(p)=1$. Congruences are in $\Z_p$ unless a quotient is explicitly normalized first. We take $v_p(0)=+\infty$. The following quantifiers are essential. The integer $m$ and the offset $j$ are fixed \emph{before} the prime varies.

\begin{thm}[Reduction to constant coefficients]\label{collapse}
Let $r\ge1$ be an integer. Suppose $x_j\in\Q$ for $j\ge0$ and, for each $m\ge1$, there exists $c_m\in\Q^\times$ such that
\begin{equation}\label{repeat}
 x_{dm+j}\equiv c_m x_j\pmod p,\qquad d=(p-1)/r
\end{equation}
for each fixed $j\ge0$ and all sufficiently large primes $p\equiv1\bmod r$. If $x$ is P-recursive, then it is C-recursive over $\Q$.
\end{thm}
\begin{proof}
First descend the coefficients of \eqref{prec} to $\Q$. For fixed degrees, expand the unknown polynomials in powers of $T$. Each equation in the tail gives a rational row of a matrix with finitely many columns. Its row space has a finite basis of rational rows. The rank of this finite matrix is unchanged by extension to $\C$, so a nonzero complex solution implies a nonzero rational one. Clear denominators.

Fix $m,j$ and substitute $n=dm+j$ in \eqref{prec}. For the finitely many offsets $j+i$ all the required congruences hold simultaneously outside a finite set of primes. Remove the prime divisors of the numerator and denominator of $c_m$. Cancelling $c_m$ gives
\[
 \sum_i P_i(j-m/r)x_{j+i}\equiv0\pmod p.
\]
Dirichlet's theorem gives infinitely many such primes. The rational number on the left must be zero. This holds for every positive $m$. For fixed $j$ the left side is a polynomial in $m$. If $M=\max_i\deg P_i$ and $c_i'$ is the coefficient of $T^M$ in $P_i$, its coefficient of $m^M$ is $(-1/r)^M\sum_i c_i' x_{j+i}$. The vector $(c_i')$ is nonzero, proving the claim.
\end{proof}

\begin{lem}[Finite image]\label{finite}
Under \eqref{repeat} with $c_m=1$, algebraicity of $x$ over $\C(n)$ implies that the set of values of $x$ is finite.
\end{lem}
\begin{proof}
The same rational row argument, applied to the columns $n^i x_n^j$, gives an integer polynomial $P\ne0$. Substitution and reduction show $P(j-m/r,x_j)=0$ in $\Q$ for every $m,j$. Thus $P(T,x_j)$ vanishes identically. Any nonzero coefficient of $P$ viewed as a polynomial in $T$ has all $x_j$ as roots.
\end{proof}

\begin{lem}[Simple characteristic roots]\label{simple}
Suppose a rational C-recursive sequence $x$ satisfies $x_{d+j}\equiv x_j\bmod p$ for every fixed $j$ and all sufficiently large primes $p\equiv1\bmod r$, with $d=(p-1)/r$. On a tail, $x_n$ is a finite sum of pure exponentials with distinct nonzero algebraic bases. If $x_n=O(n^A)$ for some real $A\ge0$, then $x$ is bounded.
\end{lem}
\begin{proof}
If the tail vanishes, the assertion is immediate. Otherwise choose a constant recurrence of minimal order $s$ on a tail, over $\Q$ by descent. Its first and last coefficients are nonzero, since a missing first term would permit a shift of the starting index and a shorter recurrence. Let $M\in\mathrm{GL}_s(\Q)$ be the companion matrix with
\[
 V_n=(x_n,\ldots,x_{n+s-1})^{\mathsf T},\qquad V_{n+1}=MV_n.
\]
The tail vectors span $\Q^s$. A nonzero linear functional annihilating them would give a shorter recurrence. Choose fixed tail indices $j_1,\ldots,j_s$ such that $S=(V_{j_1},\ldots,V_{j_s})$ is invertible. Applying the congruences to every entry gives $M^d S\equiv S$. Excluding the finitely many primes at which $M,S$ or $S^{-1}$ is not integral gives
\begin{equation}\label{matrix}
 M^d\equiv I\pmod p.
\end{equation}
The reduction is still a companion matrix. Its characteristic polynomial is therefore also its minimal polynomial, of degree $s$. It divides $X^d-1$, which splits over $\F_p$ with no multiple root because $d\mid p-1$. In particular the rational characteristic polynomial has nonzero discriminant. This yields $x_n=\sum_i c_i\alpha_i^n$ on the tail with distinct nonzero $\alpha_i$. Remove terms with zero coefficients. Multiplication of $V_n$ by the inverse of the fixed Vandermonde matrix $(\alpha_i^j)_{0\le j<s,1\le i\le s}$ gives the entries $c_i\alpha_i^n$. Polynomial growth forces every $|\alpha_i|\le1$. The sum is then bounded.
\end{proof}

\begin{thm}[Half-period criterion]\label{half}
Under \eqref{repeat} with $r=2$ and $c_m=1$, a rational sequence is P-recursive if and only if it has the form
\begin{equation}\label{power}
 x_n=\sum_{i=1}^s c_i\alpha_i^n,\qquad
 c_i\in\Q,\quad \alpha_i\in(\Q^\times)^2,
\end{equation}
with distinct bases. The empty sum is allowed.
\end{thm}
\begin{proof}
The converse follows from a constant recurrence with characteristic polynomial $\prod_i(X-\alpha_i)$. For necessity use Theorem~\ref{collapse} and Lemma~\ref{simple}. If the tail is zero, the congruences make each fixed $x_j$ zero by reduction at infinitely many primes.

Otherwise the characteristic polynomial of the minimal tail recurrence splits completely modulo every sufficiently large odd prime by \eqref{matrix}. Let $K$ be its splitting field. An element of $\operatorname{Gal}(K/\Q)$ acting trivially on the roots fixes the generators of $K$ and is the identity. If $K\ne\Q$, some element has a cycle of length greater than one. By the Chebotarev density theorem \cite{Cheb}, the corresponding conjugacy class occurs for a positive density of unramified primes. Outside the finite set of primes dividing denominators or the discriminant, Frobenius cycles give the degrees of the irreducible factors modulo $p$. This contradicts complete splitting. Thus every root $\alpha_i$ is rational.

By \eqref{matrix}, $\alpha_i^{(p-1)/2}\equiv1$ for every sufficiently large odd prime. A nonsquare would yield a nontrivial quadratic extension $\Q(\sqrt{\alpha_i})$ with a positive density of inert primes. Euler's criterion at these primes gives $-1$, a contradiction. Hence every root is a positive rational square. A rational Vandermonde system on the tail gives rational $c_i$. For any fixed $j$ the tail expression at $d+j$ reduces to $\sum_i c_i\alpha_i^j$ for infinitely many primes, hence equals $x_j$ after reduction. Equality over $\Q$ follows. This restores every initial index.
\end{proof}

\begin{cor}\label{dominant}
A strictly positive P-recursive sequence satisfying the half-period criterion has $x_n\sim C\alpha^n$ for $C,\alpha>0$.
\end{cor}
\begin{proof}
The largest base with nonzero coefficient dominates the others. Positivity forces its coefficient to be positive.
\end{proof}

\section{Local structure of the moment matrices}\label{sec:block}

We give the full argument for \eqref{family}. We will use the shifted Legendre polynomials
\[
 U_m(Y)=\frac1{m!}\left(\frac{\mathrm d}{\mathrm dY}\right)^m
 [Y^m(Y-1)^m]
 =\sum_{i=0}^m(-1)^{m+i}\binom mi\binom{m+i}iY^i.
\]
Write $C_m=\binom{2m}{m}$. The leading coefficient is $C_m$, the constant term is $(-1)^m$, and the product rule at $Y=1$ gives $U_m(1)=1$. Integrating by parts $m$ times yields
\begin{equation}\label{leg}
 \int_0^1 Y^i U_m(Y)\dd Y=0\quad(0\le i<m),\qquad
 \int_0^1 U_m(Y)^2\dd Y=\frac1{2m+1}.
\end{equation}
All boundary terms vanish. For the second integral one obtains $C_m\int_0^1 Y^m(1-Y)^m\dd Y=C_m(m!)^2/(2m+1)!$.

\subsection{The polar residue class}
Fix $p\equiv1\bmod r$ with $p\ge5$ and $a\in\Z_p$. Write $d=(p-1)/r$.
\begin{lem}\label{polar}
For $0\le t<d$ and $0\le i$ with $i+1<p$,
\[
 \begin{cases}
 b_{t+di}\in\Z_p,\quad b_{t+di}\equiv b_t\pmod p,&t<d-1,\\
 p b_{t+di}\equiv 1/(i+1)\pmod p,&t=d-1.
 \end{cases}
\]
\end{lem}
\begin{proof}
Let $N=r(t+1)+(p-1)i$. For every integer $A\ge0$,
\[
 \frac{B_N(A)-B_N}{N}=\sum_{h=0}^{A-1}h^{N-1}.
\]
This is $p$-integral and modulo $p$ depends on $N$ only through $N\bmod(p-1)$, since $N-1>0$. Approximation of $a$ by nonnegative integers in $\Z_p$ gives the same assertions for $a$ by continuity. If $t=d-1$ then $N=(p-1)(i+1)$ is a $p$-unit. The von Staudt--Clausen theorem \cite[Section~24.10]{DLMF} gives $pB_N\equiv-1\bmod p$, proving the second line.

For clarity we derive the divided Kummer congruence in the regular case, including the possibility $p\mid N$. The multiplication formula, with the term at zero separated, gives
\[
 (1-p^{N-1})\frac{B_N}{N}=
 \frac{\sum_{u=1}^{p-1}u^N}{pN}
 +\sum_{h=1}^N\binom{N-1}{h-1}\frac{p^{h-1}B_h}{h}
                    \sum_{u=1}^{p-1}u^{N-h}.
\]
The term $h=1$ vanishes modulo $p$ by pairing $u$ and $p-u$. For $h=2$, $B_2=1/6$ is integral. For $h\ge3$, $h-2-v_p(h)\ge1$ bounds the valuation from below. Write $u=\omega_u(1+pz_u)$ with $\omega_u^{p-1}=1$ and $\omega_u\equiv u\bmod p$ (Hensel's lemma). For $h\ge2$,
\[
 v_p\left(\binom Nh p^h\right)\ge v_p(N)+h-v_p(h)\ge v_p(N)+2.
\]
As $p-1\nmid N$, the sum of $\omega_u^N$ is zero. Thus the first quotient is integral and reduces to $\sum_u\omega_u^N z_u$. The factor $1-p^{N-1}$ is a unit congruent to one. The residue depends only on $N\bmod(p-1)$, as required.
\end{proof}

\subsection{Complete blocks}
Let $\LL_e(X^k)=b_{k+e}$ and give the polynomials the symmetric pairing $\LL_e(fg)$. Write $M_e$ for the matrix on the first $dm$ monomials reordered as $X^tY^i$, where $Y=X^d$, $0\le t<d$, $0\le i<m$. A simultaneous permutation leaves the determinant unchanged. Set
\[
 H_m=(1/(i+j+1))_{i,j<m},\quad
 H_m^+=(1/(i+j+2))_{i,j<m},
\]
and let $J_s$ be the reversal matrix of size $s$.
\begin{lem}\label{full}
For fixed $m\ge1$ and all sufficiently large admissible primes,
\begin{align*}
 p M_0&\equiv J_d\otimes H_m\pmod p,\\
 p M_1&\equiv (J_{d-1}\otimes H_m)\oplus H_m^+\pmod p.
\end{align*}
For both sectors $v_p(D_e(dm))=-dm$ and $M_e^{-1}$ has entries in $p\Z_p$. Moreover
\begin{equation}\label{cross}
 \frac{D_1(dm)}{D_0(dm)}\equiv
 \frac{(-1)^{m(d-1)}}{C_m}\pmod p .
\end{equation}
\end{lem}
\begin{proof}
A polar pair satisfies $t+t'+e\equiv d-1\bmod d$. In sector zero the only possible sum is $d-1$. In sector one, $t+t'=d-2$ gives the reversed first $d-1$ blocks and $t=t'=d-1$ gives one extra power of $Y$. Lemma~\ref{polar} now gives the two displays. The matrices $H_m,H_m^+$ are Gram matrices on $[0,1]$ with respective weights $1,Y$, hence invertible over $\Q$ and modulo all sufficiently large primes. More explicitly, the Cauchy determinant formula, obtained by clearing the denominators and factoring the two Vandermonde determinants, gives for $s=1,2$
\[
 \det(1/(i+j+s))_{i,j<m}
 =\frac{\prod_{0\le i<j<m}(j-i)^2}{\prod_{i,j<m}(i+j+s)} .
\]
Thus $p>2m+2$ suffices. As $pM_e$ is invertible over $\Z_p$, the assertions on inverse and valuation follow. The reversal signs have quotient $(-1)^{m(d-1)}$, since $\det J_s=(-1)^{s(s-1)/2}$. The remaining ratio is
\[
 \frac{\det H_m^+}{\det H_m}
 =\prod_{i,j<m}\frac{i+j+1}{i+j+2}
 =\prod_{i=0}^{m-1}\frac{i+1}{i+m+1}=\frac1{C_m}.
\]
\end{proof}

\subsection{The incomplete block}
\begin{thm}\label{schur}
Fix $m\ge1$ and $j\ge0$. Assume $a\in\Z_p$, $p\equiv1\bmod r$, $p>2m+2$ and $d>2j+2$. For $\ell=j,j+1$,
\begin{equation}\label{tail}
 C_m^{2\ell}\frac{D_e(dm+\ell)}{D_e(dm)}
 \equiv D_e(\ell)\pmod p .
\end{equation}
If $D_e(j),D_e(j+1)$ are $p$-units, then
\begin{equation}\label{hrep}
 C_m^2 h_{e,dm+j}\equiv h_{e,j}\pmod p.
\end{equation}
\end{thm}
\begin{proof}
Adjoin to the complete block the $\ell$ polynomials $V_t=X^t U_m(Y)$, $0\le t<\ell$. Their leading degrees are $dm+t$, and their lower terms are in the complete block. The squared basis determinant is $C_m^{2\ell}$. Write the new Gram matrix as
\[
 \begin{pmatrix}M_e&B\\B^{\mathsf T}&E\end{pmatrix}.
\]
For an entry pairing $X^uY^i$ with $V_t$, the index $u+t+e$ is at most $d+j$, strictly less than $2d-1$. Hence the only possible polar sum is $d-1$. In that case multiplication by $p$ gives residue
\[
 \sum_{h=0}^m\frac{[Y^h]U_m}{i+h+1}
 =\int_0^1Y^iU_m(Y)\dd Y=0
\]
by \eqref{leg}. Every mixed entry is therefore integral, including those in the shifted sector. For two adjoined columns, $s+t+e\le2j+1<d-1$. All terms are regular. By Lemma~\ref{polar},
\[
 E_{s,t}\equiv b_{s+t+e}U_m(1)^2=b_{s+t+e}\pmod p.
\]
All powers of $Y$ occurring in these reductions are at most $2m$, so the denominator condition in Lemma~\ref{polar} is met. Since $B^{\mathsf T}M_e^{-1}B$ has entries in $p\Z_p$, the exact Schur complement identity
\[
 C_m^{2\ell}D_e(dm+\ell)
 =D_e(dm)\det(E-B^{\mathsf T}M_e^{-1}B)
\]
gives \eqref{tail}. The empty tail has determinant one. Dividing the two normalized congruences proves \eqref{hrep}.
\end{proof}

The quotient in \eqref{tail} is formed in $\Q$ before reduction. Dividing unnormalized residues of two determinants of negative valuation would be invalid. For fixed offsets the unit conditions remove finitely many further primes once nonvanishing is known. They cannot be discarded uniformly in $j$.

\section{The positive measure and its comparison weight}\label{sec:measure}

Euler's formula for $B_{2k+2}$ and integration of the geometric series for $(e^{2\pi t}-1)^{-1}$ give
\[
 \mu_k=\frac{2(2k+1)!}{(2\pi)^{2k+2}}\zeta(2k+2)
 =\int_{\R}t^{2k}w(t)\dd t,\qquad
 w(t)=\frac{|t|}{e^{2\pi|t|}-1}.
\]
We use the continuous value at zero. Both determinants in \eqref{pos} are positive Gram determinants, on the even and odd monomials respectively. Let $P_n$ be the monic orthogonal polynomials of $w$ and $N_n=\int_{\R}P_n(t)^2 w(t)\dd t$. Reflection gives $P_n(-t)=(-1)^nP_n(t)$. Gram elimination in the two parity sectors yields
\[
 N_{2j}=A_{j+1}/A_j,\qquad N_{2j+1}=\B_{j+1}/\B_j.
\]
Multiplying adjacent terms of \eqref{q} gives both identities
\[
 q_{2j+1}q_{2j+2}=\frac{\B_{j+1}A_j}{\B_j A_{j+1}},\qquad
 q_{2j+2}q_{2j+3}=\frac{A_{j+2}\B_j}{A_{j+1}\B_{j+1}}.
\]
Thus
\begin{equation}\label{norm}
 \lambda_n=N_n/N_{n-1},\qquad
 P_{n+1}(t)=tP_n(t)-\lambda_nP_{n-1}(t)\quad(n\ge1).
\end{equation}
Indeed, $tP_n$ is orthogonal to degrees below $n-1$ by symmetry of multiplication, its diagonal term vanishes by parity, and the coefficient of $P_{n-1}$ is $N_n/N_{n-1}$.

\subsection{Convergence of the continued fraction}
For $x>0$, Binet's formula \cite[Eq.~5.9.15]{DLMF} gives
\begin{equation}\label{binet}
 \log x-\frac1{2x}-\psi(x)
 =\int_{\R}\frac{w(t)}{x^2+t^2}\dd t .
\end{equation}
Here $\psi=\Gamma'/\Gamma$ and $\psi(1)=-\gamma$. To justify evaluation of the infinite fraction we give the convergence argument. Let $\mathsf{T}_s$ be the real symmetric tridiagonal matrix of size $s$ with zero diagonal and successive off-diagonal entries $\sqrt{\lambda_1},\ldots,\sqrt{\lambda_{s-1}}$. Let $\nu_s$ be its spectral measure at the first coordinate multiplied by $\mu_0=1/12$. It is positive of mass $\mu_0$, and symmetric by conjugation with the alternating diagonal sign matrix. Iterating the first Schur complement of $ixI-\mathsf{T}_s$ gives
\[
 \int\frac{x}{x^2+t^2}\dd\nu_s(t)
 =i\mu_0[(ixI-\mathsf{T}_s)^{-1}]_{11}
 =\cfrac{\mu_0}{x+\cfrac{\lambda_1}{x+\ddots+
                         \cfrac{\lambda_{s-1}}{x}}}.
\]
For $s=1$ the last expression means $\mu_0/x$. The subscript $11$ here denotes the first coordinate. By \eqref{norm} the matrix of multiplication by $t$ on the orthonormal polynomials has these same entries. A walk starting at the first coordinate, reaching the omitted coordinate and returning has length at least $2s$. Consequently the moments of $\nu_s$ through degree $2s-1$ agree with those of $w(t)\dd t$.

The second moments give tightness. Any weak subsequential limit has all the prescribed moments, since bounded moments of a higher even degree control the tails of each fixed power. These moments determine the measure uniquely. Indeed the integrals of $\cosh(ct)$ for $0<c<2\pi$ are finite for $w$, and by monotone convergence have the same finite value for any positive measure with the same moments. Its bilateral Laplace transform is analytic on $|\Re z|<c$, with the same Taylor series at zero. Analytic continuation in the strip and uniqueness of Fourier transforms give equality of the measures. Hence $\nu_s$ converges weakly to $w(t)\dd t$. Using the bounded continuous integrand at $x=1$ and \eqref{binet} proves \eqref{gamma}.

\subsection{A comparison with explicitly computable norms}
Put $w_0(t)=t/(2\sinh(2\pi t))$, again by continuity at zero. Then
\begin{equation}\label{weights}
 w(t)=(1+e^{-2\pi|t|})w_0(t),\qquad w_0\le w\le 2w_0.
\end{equation}
The comparison polynomials are scaled Meixner--Pollaczek polynomials with parameters $1,\pi/2$ \cite[Sections 18.19, 18.22, 18.23]{DLMF}. We derive their normalization to avoid ambiguity about the measure.

\begin{lem}\label{base}
The monic polynomials and norms for $w_0$ satisfy
\[
 N_n^{(0)}=\frac{n!(n+1)!}{16^{n+1}},\qquad
 P_{2j}^{(0)}(0)=(-1)^j\frac{(2j)!}{16^j}.
\]
\end{lem}
\begin{proof}
For real $|y|<2\pi$, expansion on the two half-lines gives
\[
 \int_{\R} e^{yt}w_0(t)\dd t
 =\sum_{k\in\Z}\frac1{(2\pi(2k+1)-y)^2}
 =\frac1{16}\sec^2(y/4).
\]
The last identity is the partial fraction expansion of $\csc^2$ shifted by a half-period. Write
\[
 F(z,t)=\frac{\exp(4t\arctan z)}{1+z^2}=\sum_{n\ge0}f_n(t)z^n.
\]
Then $\lc(f_n)=4^n/n!$ and for small real $z,u$,
\[
 \int_{\R}F(z,t)F(u,t)w_0(t)\dd t
 =\frac{\sec^2(\arctan z+\arctan u)}{16(1+z^2)(1+u^2)}
 =\frac1{16(1-zu)^2}.
\]
Differentiation at the origin is justified by exponential decay, uniformly on a sufficiently small complex bidisk. Comparing coefficients gives orthogonality and squared norms $(n+1)/16$ for $f_n$. Multiplication by $n!/4^n$ makes them monic. At zero, $F(z,0)=1/(1+z^2)$ gives the second formula.
\end{proof}

A monic orthogonal polynomial minimizes the squared norm among monic polynomials of the same degree, by orthogonality to their differences. Thus \eqref{weights} yields
\begin{equation}\label{bound}
 N_n^{(0)}\le N_n\le2N_n^{(0)},\qquad
 \frac{n(n+1)}{32}\le\lambda_n\le\frac{n(n+1)}8\quad(n\ge1).
\end{equation}

\subsection{The Christoffel function at zero}
Write $K_s(0,0)=\sum_{j=0}^s P_j(0)^2/N_j$. Expansion in the orthogonal basis and Cauchy--Schwarz give
\[
 K_s(0,0)=\sup_{0\ne f,\ \deg f\le s}
 \frac{|f(0)|^2}{\int_{\R}|f(t)|^2w(t)\dd t}.
\]
Equality is attained by $\sum_{j\le s}P_j(0)P_j(t)/N_j$. The monic even polynomial $P_{2j}(t)$ is a polynomial of degree $j$ in $t^2$. Solving its moment equations by Cramer's rule gives $P_{2j}(0)=(-1)^j\B_j/A_j$ (replace the first column by the negative last moment column and move it to the end). Odd terms vanish. By \eqref{q},
\[
 K_{2n}(0,0)=\sum_{j=0}^n\frac2{u_j}.
\]
Lemma~\ref{base} gives $K_{2n}^{(0)}(0,0)=16\sum_{j=0}^n(2j+1)^{-1}$. Comparing the suprema by \eqref{weights} yields
\begin{equation}\label{log}
 8\sum_{j=0}^n\frac1{2j+1}\le \sum_{j=0}^n\frac2{u_j}
 \le16\sum_{j=0}^n\frac1{2j+1}.
\end{equation}
Only the order of growth $\log(n+2)$ will be needed.

\section{Proof of Theorem~\ref{main}}\label{sec:proof}

\begin{prop}\label{qperiod}
For every fixed $j\ge1$ and $m\ge1$, at all sufficiently large odd primes,
\begin{equation}\label{qcong}
 q_{(p-1)m+j}\equiv q_j,\qquad
 \lambda_{(p-1)m+j}\equiv\lambda_j\pmod p.
\end{equation}
\end{prop}
\begin{proof}
Take $r=2,a=0$ and $d=(p-1)/2$. For any fixed $i\ge0$, \eqref{tail} and the signs relating $D_e$ to the positive determinants give
\[
 \frac{A_{dm+i}}{A_{dm}}\equiv C_m^{-2i}A_i,\qquad
 \frac{\B_{dm+i}}{\B_{dm}}\equiv C_m^{-2i}\B_i.
\]
All fixed determinants used below are positive rationals and may be taken to be $p$-units. Write $R=\B_{dm}/A_{dm}$. By \eqref{cross}, $R^2\equiv C_m^{-2}$. Substitution in \eqref{q} gives
\[
 \frac{u_{dm+i}}{u_i}\equiv R^{-2}C_m^{-2}=1\pmod p,\qquad
 \frac{v_{dm+i}}{v_i}\equiv R^2C_m^2=1\pmod p,
\]
where the final equalities are in the residue field. Indeed the exponents of $C_m$ are $-2(i+1)-2i+4i=-2$ and $-2(i+1)-2i+4(i+1)=2$, respectively. These two congruences give the first assertion for either parity. Multiplying the congruences for $j$ and $j+1$ proves the second, including the transition across a pair.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Each parity subsequence satisfies \eqref{repeat} with $r=2,c_m=1$. If $u_n$ were P-recursive, Corollary~\ref{dominant} would imply $u_n\sim C\alpha^n$. For $\alpha>1$, $\sum 1/u_n$ converges. For $\alpha=1$ its partial sums grow linearly, and for $0<\alpha<1$ they grow exponentially. Each case contradicts \eqref{log}.

If $v_n$ were P-recursive, the same corollary would give $v_n\sim C\alpha^n$. As $u_nv_n=\lambda_{2n+1}\asymp(n+1)^2$ by \eqref{bound}, we would have
\[
 1/u_n\asymp \alpha^n/(n+1)^2.
\]
For $\alpha\le1$ the series converges and for $\alpha>1$ its partial sums grow exponentially. Again \eqref{log} is impossible.

For each parity of $\lambda$ use Theorem~\ref{collapse} and Lemma~\ref{simple}. Polynomial growth would imply boundedness, contrary to the lower bound in \eqref{bound}. This part uses no density theorem. Equivalently one may apply the same argument to the full shifted sequence $\lambda_{n+1}$ with $r=1$.

For completeness, a formal power series is D-finite if its derivatives span a finite-dimensional vector space over $\C(z)$. Equivalence with P-recursiveness of the coefficients \cite{Stanley} follows by multiplying a recurrence by powers of $z$ and using $z\,\mathrm d/\mathrm dz$ for the index. The finitely many initial terms give a polynomial right side annihilated by sufficiently many derivatives. Conversely coefficient extraction from a polynomial differential equation gives a polynomial recurrence. In either direction nonzero operators remain nonzero after collecting equal shifts, since the falling factorials of distinct degrees are linearly independent.

If $F(z)=\sum_{n\ge0}x_nz^n$ is D-finite, the two series
\[
 \frac{F(\sqrt z)+F(-\sqrt z)}2,\qquad
 \frac{F(\sqrt z)-F(-\sqrt z)}{2\sqrt z}
\]
are D-finite. Indeed the chain rule bounds the derivative span over $\C(\sqrt z)$, a finite extension of $\C(z)$. These series extract the two parities. Apply this to $x_n=q_{n+1}$ and $x_n=\lambda_{n+1}$ to finish both full-sequence assertions.
\end{proof}

\begin{cor}\label{sums}
None of the six sequences in Theorem~\ref{main} is eventually a finite sum of hypergeometric terms with rational-function shift quotients over $\C$. Nor can any of them be a finite sum of products of P-recursive sequences.
\end{cor}
\begin{proof}
Each hypergeometric term satisfies a first-order polynomial recurrence after denominators are cleared. For a P-recursive sequence, its forward shifts span a finite-dimensional space over $\C(n)$ modulo eventual equality, by solving for the last shift. Shifts of a sum lie in a sum of such spaces, and shifts of a product lie in the span of pairwise products of basis elements. Both spaces are finite-dimensional. Linear dependence of the shifts recovers \eqref{prec}.
\end{proof}

\section{Dyadic valuations of divided Bernoulli determinants}\label{sec:dyadic}

Write $s_2(n)$ for the binary digit sum, $s_2(0)=0$, and $z=\min(v_2(a),0)$. We prove the exact formula
\begin{equation}\label{dy}
 v_2(h_{e,n})=rz(2n+1+e)-v_2(r)-\mathbf1_{z=0}
                 -s_2(n)-s_2(n+e).
\end{equation}

\begin{lem}\label{pert}
For the normalized moments
\[
 t_k=\begin{cases}
 2r b_k,&z=0,\\
 r a^{-r(k+1)} b_k,&z<0
 \end{cases}
 \qquad\text{one has}\qquad t_k-\frac1{k+1}\in2\Z_2.
\]
\end{lem}
\begin{proof}
Write $N=r(k+1)$. If $a\in\Z_2$, the power sum argument of Lemma~\ref{polar} gives $(B_N(a)-B_N)/N\in\Z_2$. The two-term distribution formula gives
\[
 (1-2^{N-1})\frac{B_N}{N}
 =\frac1{2N}+\sum_{i=1}^N\binom{N-1}{i-1}\frac{2^{i-1}B_i}{i}.
\]
Each summand has valuation at least $i-2-v_2(i)\ge-1$ by von Staudt--Clausen and $B_1=-1/2$. The term $2^{N-1} B_N/N$ has valuation $N-2-v_2(N)\ge-1$ as well. Thus $B_N(a)/N-1/(2N)\in\frac12\Z_2$. Multiplication by $2r$ yields the assertion since $r$ is even.

For $z<0$ the binomial expansion gives
\[
 r a^{-N}\frac{B_N(a)}N
 =\frac1{k+1}+r\sum_{i=1}^N\binom{N-1}{i-1}\frac{B_i}{i}a^{-i}.
\]
Each summand including the factor $r$ has valuation at least $i-v_2(i)\ge1$.
\end{proof}

\begin{prop}\label{valu}
The determinants $D_e(n)$ are nonzero for all $n$, and \eqref{dy} holds.
\end{prop}
\begin{proof}
Let $T_e(n)=\det(t_{i+j+e})_{i,j<n}$ and define $L(X^k)=t_k$. By Lemma~\ref{pert} and integrality of the coefficients of $U_i$,
\[
 L(U_iU_j)-\int_0^1 U_i(x)U_j(x)\dd x\in2\Z_2.
\]
The Gram matrix in this basis is the identity modulo two by \eqref{leg}. In particular $T_0(n)\ne0$. Its valuation is $-2\sum_{i<n}v_2(C_i)$ by the squared change of basis. Legendre's factorial formula gives $v_2(C_i)=s_2(i)$, so $v_2(T_0(n+1)/T_0(n))=-2s_2(n)$.

Let $Q_n$ be the monic polynomial orthogonal to degrees below $n$ for $L$. Existence and uniqueness follow from $T_0(n)\ne0$, without positivity. Write
\[
 C_n Q_n=U_n+\sum_{i<n}d_iU_i.
\]
The equations for the $d_i$ have an invertible integral Gram matrix over $\Z_2$ and right side $(-L(U_nU_i))_{i<n}$ in $2\Z_2^n$. Thus all $d_i$ are even in $\Z_2$, and $C_nQ_n(0)$ is a unit since $U_n(0)=(-1)^n$. By Cramer's rule,
\[
 (-1)^n Q_n(0)=T_1(n)/T_0(n).
\]
Therefore $T_1(n)\ne0$ and $v_2(T_1(n+1)/T_1(n))=-s_2(n)-s_2(n+1)$.

Finally $t_k=c\,b_k$ when $z=0$, with $c=2r$. For $z<0$ we have $t_k=r(a^{-r})^{k+1}b_k$, hence $T_e(n)=r^n(a^{-r})^{n^2+en}D_e(n)$ by row and column scaling. Taking successive quotients gives \eqref{dy} in both cases.
\end{proof}

\begin{cor}\label{qval}
For $j\ge1$, $v_2(q_j)=v_2(j)-1$.
\end{cor}
\begin{proof}
At $r=2,a=0$, $v_2(\B_n/A_n)=-s_2(n)$ by the preceding proof. Formula \eqref{q} gives $v_2(u_n)=1-2-2s_2(n)+2s_2(n)=-1$. By \eqref{norm},
\[
 v_2(u_nv_n)=s_2(n)-s_2(n+1)=v_2(n+1)-1.
\]
The last equality counts the trailing ones in $n$. Thus $v_2(v_n)=v_2(n+1)$.
\end{proof}

\section{Multiplicative differences and arithmetic progressions}\label{sec:mult}

For nonzero sequences the shift $E$ acts by $(EY)(n)=Y(n+1)$. For $F(X)=\sum f_i X^i\in\Z[X]$ put $Y^{F(E)}(n)=\prod_iY(n+i)^{f_i}$. Composition corresponds to multiplication of exponent polynomials, so
\begin{equation}\label{diff}
 \delta^k Y(n)=Y^{(E-1)^k}(n)
 =\prod_{i=0}^kY(n+i)^{(-1)^{k-i}\binom ki}.
\end{equation}
For valuations we use the ordinary additive difference $\Delta=E-1$.

\begin{lem}\label{closure}
Sequences algebraic over $\C(n)$ are closed under shifts, restriction to $Ln+b$ with $L\ge1$, products, and reciprocation of eventually nonzero sequences. In particular if $\delta^kY$ is algebraic then $\delta^k(Y(Ln+b))$ is algebraic, with the left difference taken in $n$.
\end{lem}
\begin{proof}
For restriction substitute $LT+b$ for $T$ in an annihilating polynomial. For reciprocation reverse its powers of the second variable. In the ring of complex sequences modulo eventual equality, rational functions of the index form a field. Each algebraic sequence satisfies a monic polynomial over this field. Products of bounded powers of two such sequences span a finite-dimensional algebra by reduction of powers. Thus powers of their product are linearly dependent. This argument does not require the entire sequence ring to be a field. Finally
\begin{equation}\label{restriction}
 \delta^k(Y(Ln+b))=\prod_{i=0}^{k(L-1)}
   (\delta^kY)(Ln+b+i)^{[X^i](1+X+\cdots+X^{L-1})^k}
\end{equation}
by factoring $(X^L-1)^k$. The asserted closure now follows.
\end{proof}

\begin{lem}\label{slow}
If a rational C-recursive sequence has eventually nonzero terms and $v_2(x_n)=o(n)$, then the valuations of its nonzero terms are bounded below.
\end{lem}
\begin{proof}
Its ordinary generating series is a reduced rational function $A(X)/B(X)$ over $\Q$ with $B(0)=1$, by multiplication by the reversed recurrence polynomial. Its $2$-adic radius of convergence is one by the root test. A zero of $B$ in the open unit disk over a finite extension of $\Q_2$ would force $A$ to vanish there as well, by evaluating $B\sum x_nX^n=A$. Thus every factor $1-\alpha X$ of $B$ has $|\alpha|_2\le1$. This implies $B\in\Z_2[X]$ and $1/B\in\Z_2[[X]]$. The minimum valuation of the nonzero coefficients of $A$ is a lower bound.
\end{proof}

\subsection{A uniform argument for the determinant sequences}
We state the calculation for a slightly wider class needed for the signed moments. Suppose $g=\delta Y$ is a nonzero rational sequence satisfying \eqref{repeat} with constants $c_m$, and
\begin{equation}\label{digit}
 v_2(g(n))=a_0n+c-A s_2(n)-B s_2(n+1),
 \qquad a_0,c\in\Z,\quad A>0,\quad B\ge0
\end{equation}
with $A,B$ integers. Here $a_0$ denotes a slope only within this calculation.

\begin{prop}\label{uniform}
For $Z(n)=Y(Ln+b)$ with $L\ge1,b\ge0$, no $\delta^k Z$ is algebraic over $\C(n)$ for any $k\ge0$. Furthermore $\delta^k Z$ is not P-recursive for $k=1$ or $k\ge3$.
\end{prop}
\begin{proof}
Let $G=\delta Z$. Telescoping gives
\[
 G(n)=\prod_{i=0}^{L-1}g(Ln+b+i).
\]
At $n=dm+j$ this uses \eqref{repeat} with multiplier index $Lm$, so $G(dm+j)\equiv c_{Lm}^{L}G(j)$. For $k\ge2$, $W_k=\delta^k Z=\delta^{k-1}G$ satisfies \eqref{repeat} with constant one, since the exponents in \eqref{diff} sum to zero. The constants for distinct $m$ need not be related.

Put $x=Ln+b$ and use the polynomial
\[
 T(X)=(1+X+\cdots+X^{L-1})(A+BX).
\]
Summing \eqref{digit} gives $v_2(G(n))=a_0L^2 n+c'-T(E)s_2(x)$, where $E$ inside $T$ shifts $x$ by one and $c'$ is constant. Choose $1\le u\le L$ such that $2^{v_2(L)}\mid b+u$. For infinitely many arbitrarily large $t$,
\[
 n_t=(b+u)(2^t-1)/L
\]
is integral, by taking multiples of the order of two modulo the odd part of $L$ (no restriction if that part is one). Now $x=(b+u)2^t-u$. At fixed offsets $i<u$,
\[
 s_2(x+i)=s_2(b+u-1)+t-s_2(u-i-1),
\]
whereas for $i\ge u$ it is $s_2(b+u)+s_2(i-u)$ for large $t$. The total coefficient of the first $u$ digits in $T$ is $Au+B(u-1)>0$. Hence the valuation of $2^{-a_0L^2n}G(n)$ is $O(\log(n+2))$ but unbounded below. P-recursiveness of $G$ would imply C-recursiveness by Theorem~\ref{collapse}, preserved by this geometric normalization (substitute into the recurrence). Lemma~\ref{slow} rules it out.

For $k\ge2$ applying $\Delta^{k-1}$ to $v_2(G(n))$ amounts to applying $(E^L-1)^{k-1}$ to the digit term. At $n_t$ all shifts by $L$ or more have bounded digit sums. The affine term contributes at most a constant. Therefore
\begin{equation}\label{spike}
 v_2(W_k(n_t))=(-1)^k(Au+B(u-1))t+O(1).
\end{equation}
Thus $W_k$ has infinite image, contradicting Lemma~\ref{finite} if it were algebraic. Algebraicity for $k=0,1$ would imply it for $k=2$ by Lemma~\ref{closure}.

For $k\ge3$ a negative unbounded subsequence is needed even when \eqref{spike} has positive sign. Expand
\[
 (X^L-1)^{k-1}T(X)=
 \sum_{h=0}^{k-1}\eta_h X^{Lh}T(X),\qquad
 \eta_h=(-1)^{k-1-h}\binom{k-1}h.
\]
For $0\le h\le k-2$ evaluate at $n=n_t-h$ so that the digit boundary is at offset $Lh+u$. The total coefficient before the boundary is
\[
 S_h=L(A+B)\sum_{i<h}\eta_i
       +\eta_h(Au+B(u-1)).
\]
For odd $k$ take $h=0$, which gives $S_0>0$. For even $k\ge4$ the two choices $h=1$ and $h=k-2$ for the \emph{same} $u$ give
\[
 S_1=-L(A+B)+(k-1)D,\qquad
 S_{k-2}=(k-2)L(A+B)-(k-1)D,
 \quad D=Au+B(u-1).
\]
Their sum is $(k-3)L(A+B)>0$. Thus one is strictly positive, with no change of $u$ required. For each fixed offset below the boundary the digit sum is $t+O(1)$, and above or at it the digit sum is $O(1)$, by the same complement calculation. Hence $v_2(W_k(n_t-h))=-S_h t+O(1)$ is unbounded below and is globally $O(\log(n+2))$. Theorem~\ref{collapse} and Lemma~\ref{slow} finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{general}]
Proposition~\ref{valu} proves nonvanishing. For $Y=D_e$ in Proposition~\ref{uniform}, Theorem~\ref{schur} gives $c_m=C_m^{-2}$ for the quotients. The digit coefficients are $(2,0)$ for $e=0$ and $(1,1)$ for $e=1$ by \eqref{dy}. This proves the first two assertions.

For $r=2,a=0$, $|h_{e,n}|=N_{2n+e}$, so by \eqref{bound}
\[
 |\delta^2D_e(n)|=\lambda_{2n+e+1}\lambda_{2n+e+2}\asymp(n+1)^4.
\]
Formula \eqref{restriction} with $k=2$ gives growth of order $(n+1)^{4L^2}$ for $|\delta^2(D_e(Ln+b))|$, since the exponents are nonnegative and sum to $L^2$. The congruence constant for this second difference is one as in Proposition~\ref{uniform}. Theorem~\ref{collapse} and Lemma~\ref{simple} exclude P-recursiveness.
\end{proof}

\subsection{A joint algebraic independence result}
The first-order obstruction also holds jointly. We include this strengthening because two determinant sectors occur in the continued fraction. Independence here means that no nonzero polynomial in the displayed sequences with coefficients in $\C(n)$ vanishes on a tail.

\begin{thm}\label{ind}
For the full family \eqref{family}, the three sequences $h_{0,n},h_{1,n},D_0(n)$ are algebraically independent over $\C(n)$. The last sequence may instead be $D_1(n)$.
\end{thm}
\begin{proof}
Suppose a relation exists. Clear rational functions of $n$ and descend to integer coefficients by the rational row argument of Theorem~\ref{collapse}. Write the relation as
\[
 \sum_{\ell=0}^s D_e(n)^\ell P_\ell(n,h_{0,n},h_{1,n})=0,
 \qquad P_s\ne0.
\]
At $n=dm+j$, Lemma~\ref{full} and \eqref{tail} give $v_p(D_e(n))=-dm$ for all sufficiently large admissible primes. Both quotients are units there. Divide by $D_e(n)^s$ and reduce modulo $p$. All lower powers disappear. By \eqref{hrep} and infinitely many primes,
\[
 P_s(j-m/r,C_m^{-2}h_{0,j},C_m^{-2}h_{1,j})=0
 \qquad(m\ge1,\ j\ge0).
\]
Write $P_s=\sum_{\nu=t}^T F_\nu$ with $F_\nu$ homogeneous of degree $\nu$ in the last two variables and $F_t\ne0$. Multiply the equality by $C_m^{2t}$ and hold $j$ fixed. The sum of terms of higher degree tends to zero as $m\to\infty$, since $C_m\ge4^m/(2m+1)$ and the first argument grows linearly. Therefore the polynomial $F_t(j-m/r,h_{0,j},h_{1,j})$ in $m$ tends to zero, hence vanishes identically. Dividing by $h_{0,j}^t$ gives
\[
 F_t(T',1,h_{1,j}/h_{0,j})=0
\]
identically in $T'$ for every $j$. By \eqref{dy},
\[
 v_2(h_{1,j}/h_{0,j})=rz+v_2(j+1)-1,
\]
which takes infinitely many values. Every coefficient of $F_t(T',1,X)$ in $T'$ thus vanishes as a polynomial in $X$. Homogeneity forces $F_t=0$, a contradiction.
\end{proof}

\subsection{Differences of the continued-fraction coefficients}
\begin{cor}\label{alglambda}
No multiplicative difference of any order $k\ge0$ of $q_j$ or $\lambda_j$ is algebraic over $\C(j)$. The same holds separately for $q_{2n+2}$ and each parity of $\lambda$.
\end{cor}
\begin{proof}
Each of the three indicated subsequences satisfies \eqref{repeat} with $r=2$ and constant one, as does each multiplicative difference. By Corollary~\ref{qval}, the valuations of $q_{2n+2},\lambda_{2n+1},\lambda_{2n+2}$ are respectively
\[
 v_2(n+1),\qquad v_2(n+1)-1,\qquad v_2(n+1)-1 .
\]
At $n=2^t-1$, their $k$th differences have valuation $(-1)^kt+O_k(1)$, since $v_2(2^t+i)=v_2(i)$ for $1\le i\le k$ and $2^t>k$. Apply Lemma~\ref{finite}. To see the full-sequence step explicitly, for $y=q$ or $\lambda$ we have
\[
 \delta^k(y_{2n+2})=\prod_{i=0}^k
       ((\delta^k y)_{2n+2+i})^{\binom ki}.
\]
The left side uses step two in the original index. If the full step-one difference were algebraic, Lemma~\ref{closure} would make the right side algebraic. This contradicts the proved even-index assertion.
\end{proof}

\section{Signed moments and the J-fraction normalization}\label{sec:signed}

Let $\rho_j=B_{j+1}/(j+1)$, $\HH_N=\det(\rho_{i+j})_{i,j<N}$ and $\KK_N=\det(\rho_{i+j+1})_{i,j<N}$. In \cite{JY} size $N$ corresponds to index $N-1$. Here $\rho_0=-1/2$, $\rho_{2j}=0$ for $j\ge1$ and $\rho_{2j+1}=(-1)^j\mu_j$.

\begin{prop}\label{signed}
For $n\ge0$,
\begin{align*}
 \HH_{2n}&=(-1)^n A_n^2,&
 \HH_{2n+1}&=\tfrac12(-1)^{n+1}(\B_n)^2,\\
 \KK_{2n}&=(-1)^n A_n\B_n,&
 \KK_{2n+1}&=(-1)^n A_{n+1}\B_n .
\end{align*}
\end{prop}
\begin{proof}
Simultaneously order rows and columns by parity with even indices first. For $\KK$ the matrix becomes block diagonal with the two signed sectors $D_0,D_1$ of the corresponding sizes. For $\HH_{2n}$ the odd-odd block is zero, so the odd rows consume all even columns in each nonzero determinant term. Exchanging the two column blocks contributes $(-1)^{n^2}=(-1)^n$ and leaves two diagonal blocks of determinant $A_n$. For $\HH_{2n+1}$ there is one more even column than odd rows. Exactly one even-even entry must be used, necessarily $\rho_0$. Deleting its row and column gives the preceding calculation with the shifted sector $D_1(n)$. Its sign disappears upon squaring.
\end{proof}

\begin{cor}\label{signedcor}
For $\HH,\KK$ and their restrictions to any arithmetic progression, no multiplicative difference of order $k\ge0$ is algebraic over the index.
\end{cor}
\begin{proof}
For each parity sequence $Y$ in Proposition~\ref{signed}, its first quotient is, up to a fixed sign, a product of two $h$ factors at $n$ or $n+1$. In the order $\HH_{2n},\HH_{2n+1},\KK_{2n},\KK_{2n+1}$ the products without signs are
\[
 h_{0,n}^2,\quad h_{1,n}^2,\quad h_{0,n}h_{1,n},\quad h_{0,n+1}h_{1,n}.
\]
Hence the multiplier in \eqref{repeat} is $C_m^{-4}$. The digit coefficients $(A,B)$ in \eqref{digit} are respectively $(4,0),(2,2),(3,1),(1,3)$. Apply Proposition~\ref{uniform} to each. Any progression of the full sequence restricts further, by taking even values of its running index, to a progression in a single parity sequence. Equation \eqref{restriction} proves the assertion.
\end{proof}

\begin{prop}\label{jacobi}
Let $R_n$ be the monic orthogonal polynomials for the formal moment functional $\rho$. Set $q_0=0$. In the convention $R_0=1$, $R_1(y)=y+\beta_1$ and
\[
 R_{n+1}(y)=(y+\beta_{n+1})R_n(y)+\alpha_{n+1}R_{n-1}(y)
 \qquad(n\ge1)
\]
of \cite[Eq.~(13)]{JY}, one has
\[
 \alpha_{n+1}=q_n^2\quad(n\ge1),\qquad
 \beta_{n+1}=q_{n+1}-q_n\quad(n\ge0).
\]
Both coefficient sequences are non-P-recursive.
\end{prop}
\begin{proof}
Nonvanishing of $\HH_n$ gives the monic polynomials by linear algebra. Cramer's rule and Proposition~\ref{signed} yield
\[
 R_n(0)=(-1)^n\KK_n/\HH_n,\qquad
 R_{2j}(0)=\B_j/A_j,\qquad R_{2j+1}(0)=2A_{j+1}/\B_j.
\]
Their successive ratios are $q_n=R_n(0)/R_{n-1}(0)$ for $n\ge1$. As in \eqref{norm}, symmetry of multiplication for the bilinear form gives the coefficient of $R_{n-1}$ in $yR_n$ as the ratio of two formal squared norms. The norms equal $\HH_{n+1}/\HH_n$ by triangular elimination. Therefore
\[
 \alpha_{n+1}=-\frac{\HH_{n+1}\HH_{n-1}}{\HH_n^2}.
\]
For $n=2j+1$ this is $4 A_{j+1}^2 A_j^2/(\B_j)^4$, and for $n=2j+2$ it is $(\B_{j+1}\B_j)^2/(4A_{j+1}^4)$. Evaluating the recurrence at zero gives $q_{n+1}=\beta_{n+1}+q_n$, and $R_1(0)=q_1$ gives the initial case.

If $\beta$ were P-recursive, substituting $\beta_n=q_n-q_{n-1}$ in a nonzero recurrence would give a nonzero recurrence for $q$, since the highest shifted term survives. If $\alpha$ were P-recursive, restriction would make $u_n^2$ P-recursive. By \eqref{qcong} this positive sequence satisfies the half-period criterion. Corollary~\ref{dominant} would give $u_n\sim\sqrt C\,\alpha^{n/2}$ for a positive constant base $\alpha$, which contradicts \eqref{log}. This argument uses no general inference from a sequence to its square.
\end{proof}

\section{The scope of the product obstruction}

\begin{defn}
Let $\mathcal P$ consist of the eventually nonzero sequences $Y$ for which $\delta^kY$ is algebraic over $\C(n)$ for at least one fixed $k\ge0$. We identify sequences that agree on a tail.
\end{defn}

\begin{prop}\label{class}
The class $\mathcal P$ is the smallest class containing all eventually nonzero algebraic sequences and closed under finite multiplication, division, fixed shifts and the operation
\[
 f\longmapsto \left(n\longmapsto \prod_{j=n_0}^{n-1}f(j)\right)
\]
with $n_0$ beyond the zeros and poles. 
\end{prop}
\begin{proof}
By Lemma~\ref{closure}, once a difference is algebraic, all higher differences are algebraic. Thus two sequences may be brought to a common order before multiplying or dividing. A running product has first quotient $f$ and increases the required order by at most one. Conversely each step of recovering $\delta^{j-1}Y$ from $\delta^jY$ uses one running product and one nonzero initial constant. This proves minimality.

\end{proof}

Thus Theorem~\ref{general}, Corollary~\ref{alglambda} and Corollary~\ref{signedcor} exclude every such representation for the sequences specified there. For clarity, any fixed multiplicative difference of a sequence outside $\mathcal P$ is itself outside $\mathcal P$, directly from the definition.

\begin{cor}
For the determinants in Theorem~\ref{general} and Corollary~\ref{signedcor}, even formulas given separately on the classes of a finite arithmetic partition are excluded if on each class they belong to $\mathcal P$. This includes finite products and quotients of factorials, gamma functions and Barnes $G$-functions of affine arguments with rational slopes, multiplied by constant bases raised to polynomial powers. All factors are assumed defined and nonzero eventually in the given class.
\end{cor}
\begin{proof}
Refine the partition to clear the finitely many denominators of the slopes. The quotient for each gamma factor is now a rational function by $\Gamma(z+1)=z\Gamma(z)$. A Barnes factor has first quotient a finite product or quotient of gamma factors by $G(z+1)=\Gamma(z)G(z)$. Negative integer shifts use the inverse identities. For $\exp(P(n))$ ordinary differencing of $P$ terminates, so a sufficiently high multiplicative difference is one. Lemma~\ref{closure} preserves membership upon refinement. On the determinant side every progression is excluded.
\end{proof}

For the full $q$ and $\lambda$ the same gamma and Barnes obstruction with rational slopes follows by a separate argument. A formula that becomes a member of $\mathcal P$ on each residue class modulo $L$ need not itself be in $\mathcal P$. To cover these particular sequences, restrict to indices $2L(n+1)$. For $x_n=q_{2L(n+1)}$ or $\lambda_{2L(n+1)}$, \eqref{qcong} with multiplier $Lm$ gives \eqref{repeat} with $r=2,c_m=1$. The valuation is $v_2(n+1)$ plus a constant by Corollary~\ref{qval}. The proof of Corollary~\ref{alglambda} now applies unchanged, so even this single progression excludes such a partition.

\subsection{Two limitations}
The product class does not include unrestricted polynomial powers of variable bases. For example, $n$ is algebraic but $n^n\notin\mathcal P$. Indeed, if a nonzero rational sequence $y_n$ is algebraic in our sense, descent and removal of a common power of $X$ give an equation $\sum_{i=0}^d a_i(n)y_n^i=0$ with $a_i\in\Z[T]$ and $a_0 a_d\ne0$. For large $n$ neither endpoint vanishes. If $v_2(y_n)>0$ then $v_2(y_n)\le v_2(a_0(n))$ by the equation. Reversal gives the corresponding bound from $a_d$ for negative valuations. Hence $|v_2(y_n)|=O(\log n)$. In contrast, for $Y(n)=n^n$ and $n=2^t$, the term at shift zero in \eqref{diff} contributes $(-1)^k 2^t t$ to $v_2(\delta^kY(n))$. The remaining finitely many terms contribute $O_k(2^t)$, for every fixed $k$. This contradicts the necessary bound.

Nor is $\mathcal P$ closed under addition. Both $2^n$ and $1$ belong to it. For $Y(n)=2^n+1$ and $k\ge2$,
\[
 \log(\delta^kY(n))=\Delta^k\log(1+2^{-n})
 =(-1/2)^k2^{-n}+O_k(4^{-n}).
\]
Thus $z_n=\delta^kY(n)-1$ is eventually nonzero and exponentially small. If it were algebraic, remove the smallest power of its variable from a polynomial relation. Its nonzero constant coefficient in $\C[n]$ would tend to zero, since every remaining term is polynomially bounded times an exponentially small quantity. This is impossible. The lower orders are excluded by Lemma~\ref{closure}. Consequently the obstruction to finite sums in Corollary~\ref{sums} and the obstruction to nested products have different scopes. We do not exclude all sums of nested products or arbitrary formulas with joint dependence on an external index and an internal product index. For symbolic representation of nested hypergeometric products in difference rings see \cite{OS}.

\section{Computational certificates}\label{sec:cert}

The proofs above are independent of computation. The accompanying programs supply exact, reproducible tests of signs, normalizations, divisibility conditions and exceptional primes. The files in \texttt{anc/} use no network access or numerical tolerances. From the source directory run, without Python optimization,
\begin{verbatim}
python3 anc/classical.py
python3 anc/family.py
python3 anc/classical.py --large
\end{verbatim}
The first two commands use only the Python standard library (Python 3.10 or later). The last uses \texttt{python-flint} (tested with 0.9.0) for integer determinants. The expected outputs are \texttt{classical.log}, \texttt{family.log} and \texttt{large.log}, respectively. A failed assertion terminates the corresponding run.

\subsection{Classical determinants}
The first program obtains Bernoulli numbers by their triangular recurrence, clears all moment denominators by a common integer $S$, and divides each integer determinant of size $n$ by $S^n$. The small run uses fraction-free Bareiss elimination. All leading principal minors used without pivoting are nonzero by the positive measure and Proposition~\ref{signed}. The extended run uses FLINT. It also checks \eqref{norm} and \eqref{bound}, the value of the kernel and \eqref{log}, and reconstructs monic polynomials from the recurrence. For degrees $0$ through $35$ each polynomial is paired with each monomial up to its own degree and checked against the original moments. Both signed factorizations and the constant-term formulas are checked through size $36$.
\begin{center}
\begin{tabular}{lrr}
\toprule
Quantity & Standard & Extended\\
\midrule
Largest size per positive sector &24&80\\
Values of $q_j$ &48&160\\
Values of $\lambda_j$ &47&159\\
Kernel sums &24&80\\
Signed determinant identities &74&74\\
Admissible comparisons for $q$ &114&696\\
Admissible comparisons for $\lambda$ &97&651\\
\bottomrule
\end{tabular}
\end{center}

For a sequence $s=q$ or $\lambda$ of computed length $M$, take primes $11\le p\le157$, $0\le i<10$ and compare entries at indices $i+1$ and $i+1+(p-1)m$. Put $j=\lfloor(i+\mathbf1_{s=\lambda})/2\rfloor$. The size filters are
\[
 d>2j+2,\qquad
 1\le m\le\min\left(\frac{p-3}{2},\left\lfloor\frac{M-1-i}{p-1}\right\rfloor\right).
\]
Before testing the difference, the script checks all $A_t,\B_t$ for $\lfloor i/2\rfloor\le t\le j+1$ for $p$-unit status. This sufficient filter is deliberately conservative. Of the extended tests, $24$ for $q$ and $33$ for $\lambda$ are excluded after the size filters. Of these, $8$ and $15$ respectively actually fail the congruence, all at $43$ or $79$. For example, $A_2=79/302400$, and $43$ divides the numerators of $\B_3$ and $A_5$. These failures illustrate the quantifiers in Proposition~\ref{qperiod}. Every admissible comparison succeeds.

\subsection{Rational parameters and even steps}
The second program generates Bernoulli polynomials independently from
\[
 B_n(a)=\sum_{k=0}^n\frac{(-1)^k}{k+1}
       \left.\Delta^k X^n\right|_{X=a}.
\]
Indeed the exponential generating function on the right is $e^{at}\sum_{k\ge0}(-1)^k(e^t-1)^k/(k+1)=e^{at}t/(e^t-1)$. Exact symmetric elimination gives the successive ratios as pivots. The five pairs $(r,a)$ are
\[
 (2,0),\quad(2,1/2),\quad(4,2/3),\quad(6,-5/6),\quad(8,3/8).
\]
For each sector, sizes through $24$ give $240$ checks of \eqref{dy} in total. Using primes from $11$ to $43$ with $r\mid p-1$ and the size conditions of Theorem~\ref{schur}, the program checks $780$ instances of \eqref{tail} counting repeated endpoints, and $362$ admissible instances of \eqref{hrep}. The tests include parameters with negative dyadic valuation. No finite list of congruences is used to infer a statement for infinitely many primes.

\section*{Provenance}
The author proposed the underlying method and directed the research. OpenAI's ChatGPT assisted extensively with the development and checking of proofs, literature searches, preparation of the computational checks and drafting of the manuscript. The programs provide finite checks of the formulas. They are not a formal verification of the proofs.

\end{document}